\documentclass[11pt,letterpaper]{article}
\usepackage{iftex}
\ifPDFTeX
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\fi
\usepackage{amsmath,amssymb,booktabs,microtype}
\usepackage[letterpaper,hmargin=0.98in,top=0.85in,bottom=0.83in,headheight=14pt,headsep=16pt,footskip=25pt]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{HTML}{164C54}
\definecolor{muted}{HTML}{42545D}
\usepackage[colorlinks=true,urlcolor=ink,linkcolor=ink,citecolor=ink,
 pdfauthor={Joshua Wicoff},
 pdfsubject={Open Inquiry, preprint v1.1, 26 December 2026},
 pdftitle={The weighted cage number n(2,5,7) is 38}]{hyperref}
\fancypagestyle{first}{\fancyhead{}}
\newcommand{\sect}[1]{\par\addvspace{7pt}{\large\sffamily\bfseries\color{ink}#1\par}\nobreak}
\newcommand{\lead}[1]{\textbf{#1.}\enspace}
\newcommand{\ms}[1]{\texttt{#1}}
\newcommand{\thetitle}{The weighted cage number \(n(2,5,7)\) is 38}
\begin{document}
\thispagestyle{first}
\pdfbookmark[1]{The weighted cage number n(2,5,7) is 38}{title}
\begin{center}
{\LARGE\bfseries\thetitle\par}
\vspace{2pt}
{\sffamily Joshua Wicoff \quad {\small Independent Researcher \quad \href{https://orcid.org/0009-0004-8884-2305}{ORCID 0009-0004-8884-2305}}\par}
\end{center}
\lead{Abstract}We determine the minimum order of a graph with two light and five
heavy edges at each vertex and minimum cycle weight seven. A packing argument
rules out equality in the Moore bound. An exhaustive search then excludes the
98 possible light layers up to isomorphism at orders 34 and 36. We give three pairwise nonisomorphic
weighted examples of order 38. We do not classify the minimizers.

We use the convention of Araujo-Pardo, De la Cruz, Matamala and Piza\~na~[1].
Consider a nonempty finite simple graph whose edges split into edge-disjoint spanning layers
\(L,H\), regular of degrees \(a,b\), with edge weights \(1,2\), respectively. Its girth is the least sum
of weights on a simple cycle. Write \(n(a,b,g)\) for the least order with girth
\emph{equal} to \(g\). Neither layer need be connected.

The general bounds of [1, Theorems 3.5(1) and 4.1] give \(32\le n(2,5,7)\le490\)
since \(C_7\) and the 35-regular graph \(K_{35,35}\) of girth four give the upper bound. Table~3 of the author version
leaves this entry blank. An earlier abstract [2] mentions computations without
giving this value. These comparisons leave priority open.

\lead{Theorem}\emph{We have \(n(2,5,7)=38\). At least three weight-preserving
isomorphism classes attain this order.}

\pdfbookmark[1]{1 Three examples on one light cycle}{section1}
\sect{1\quad Three examples on one light cycle}
On \(\mathbb Z/38\mathbb Z\) take all light edges \(\{i,i+1\}\). For graph \(A\),
include every heavy pair \(\{i,j\}\) below and its image under
\(\rho(x)=1-x\pmod {38}\), taking the union. Of the 49 pairs, only
\(\{4,35\},\{10,29\},\{16,23\}\) are fixed. This gives \(2\cdot49-3=95\) edges.
\begin{center}\small
\begin{tabular*}{.87\linewidth}{@{\extracolsep{\fill}}rlrlrlrl@{}}
\toprule
\(i\)&\(j\)&\(i\)&\(j\)&\(i\)&\(j\)&\(i\)&\(j\)\\
\midrule
0&5, 8, 11, 14, 17&5&20, 23, 26, 32&9&21, 24&13&22\\
2&7, 10, 13, 16, 19&6&11, 14, 17, 28&10&15, 18, 26, 29&14&19\\
3&21, 24, 27, 30, 33&7&22, 25, 30&11&20, 23&15&21\\
4&9, 12, 15, 18, 35&8&13, 16, 19, 27&12&17, 25&16&23\\
\bottomrule
\end{tabular*}
\end{center}
Make each change separately to the expanded \(A\), without reflecting the change.
\[
\begin{array}{clcl}
 B& \{14,27\},\{12,25\} &\longrightarrow& \{14,25\},\{12,27\},\\
 C& \{16,23\},\{15,21\} &\longrightarrow& \{16,21\},\{15,23\}.
\end{array}
\]
All three pass the degree and cycle checks in Section~2. Each contains
\(0,1,22,23,37,0\), of weight \(1+2+1+2+1=7\). Let \(s_j\) count heavy edges
at light distance \(j\). The switch to \(B\) replaces two distances of 13 by
11 and 15. The switch to \(C\) replaces 7 and 6 by 5 and 8. A weighted
isomorphism must preserve \(L\) and hence \((s_5,s_{13})\). The respective
pairs \((16,2),(16,0),(17,2)\) separate \(A,B,C\).

\lead{Quick verification}In the \href{https://joshuawicoff.com/weighted-cage/weighted-cage-supplement.zip}{verification package}, enter \ms{supplement}. Run \ms{python3 quick.py} to check the edge lists in \ms{witnesses.json}. Run \ms{python3 reproduce.py} for both JavaScript searches and their controls. Add \ms{-{}-paths} for the C++ search. A cutoff or missing ledger row fails the check.

\newpage
\pdfbookmark[1]{2 Detecting short cycles}{section2}
\sect{2\quad Detecting short cycles}
\lead{Direct check of the examples}For each list, insert each unordered edge once,
rejecting loops, repeated pairs, invalid labels or overlap. The light neighbors of
each \(i\) are \(i\pm1\) and its heavy degree is five. Extend a simple path from
each \(s\) using only vertices larger than \(s\) after the start. Extend only while
the new weight is less than eight. Test closing edges to \(s\) separately, up to
weight eight. With at least three vertices, count a closure only if the first
neighbor of \(s\) is smaller than the last one.

Every cycle through weight eight is counted once, by its least vertex and one
of its two directions. Positive weights justify the stopping rule. The counts are
\begin{center}\small
\begin{tabular}{@{}crrrrrr@{}}
\toprule
Graph & Edges in \(L\)& Edges in \(H\)& Weight \(\le6\)& Weight 7& Weight 8& \((s_5,s_{13})\)\\
\midrule
\(A\)&38&95&0&298&615&\((16,2)\)\\
\(B\)&38&95&0&298&606&\((16,0)\)\\
\(C\)&38&95&0&301&604&\((17,2)\)\\
\bottomrule
\end{tabular}
\end{center}
This proves attainment. We now exclude all smaller orders even for girth \emph{at least} seven.

\lead{Local criterion}Write \(d\) for distance in \(L\), infinite between components.
The girth is at least seven if and only if all of the following hold.
\begin{enumerate}
\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}\setlength{\topsep}{0pt}
\item Every cycle of \(L\) has length at least seven.
\item Every heavy edge \(xy\) has \(d(x,y)\ge5\).
\item For any distinct heavy edges \(xy,uv\), both endpoint matchings satisfy
\[
 d(x,u)+d(y,v)\ge3,\qquad d(x,v)+d(y,u)\ge3. \tag{1}
\]
\item \(H\) contains no triangle.
\end{enumerate}
A cycle of weight at most six has at most three heavy edges. With zero or one,
it violates the first or second condition. With two, the two light arcs, one
possibly empty, give a matching of total length at most two. With three, all
its edges are heavy. Conversely, a failed matching in (1) joins the two edges by
shortest light paths to give a closed walk of weight at most six. Even if the
paths overlap, each heavy edge occurs exactly once. The support cannot be a
forest, since a closed walk crosses each cut evenly. Hence it contains a simple
cycle of weight at most six. The other failures give short cycles directly.

\lead{Failure control}Replacing \(\{8,19\},\{7,34\}\) in \(A\) by
\(\{8,34\},\{7,19\}\) preserves degrees and both distance tests but yields three
heavy triangles, including \(8,13,34,8\).

\pdfbookmark[1]{3 The Moore bound and its equality case}{section3}
\sect{3\quad The Moore bound and its equality case}
Since \(5n=2|E(H)|\), the order is even. The odd-girth Moore argument of
[1, Section~4] counts nonbacktracking paths of weight at most three from a fixed
vertex. Each path is simple, and two distinct such paths cannot end together.
The first repetition on a nonbacktracking path gives a cycle. Two different
simple paths between the same vertices contain a cycle in their union.
In either case its weight would be at most six. Including the empty path gives
\[
 \underbrace{7}_{\text{light only}}+
 \underbrace{5}_{H}+\underbrace{10}_{LH}+\underbrace{10}_{HL}=32.
\]
Thus every component has at least 32 vertices.

\newpage
\lead{The packing at 32}In \(V\times V\) use the sum of the two light distances.
Mark both orientations of every heavy edge. Take the radius-one cross at each
mark, consisting of its center and the four cells one light step away in either
coordinate. The centers are at distance at least three by (1), or at least ten
for opposite orientations of the same edge. Thus the crosses are disjoint.
Each avoids the band \(d(x,y)\le3\), since a mark has \(d(x,y)\ge5\).

Each row has 15 covered cells from its five marks and five more from each
neighboring row. The band has seven cells in that row. At order 32 the crosses
therefore cover \emph{every} cell outside the band exactly once.

Fix a source cycle and a target cycle of length \(q\). Let \(c_i\) count marks from
source vertex \(i\) into that target. With cyclic indices, exact coverage gives
\[
 c_{i-1}+3c_i+c_{i+1}=q-7\delta ,
 \qquad \delta=\mathbf 1_{\{\text{same cycle}\}} .
\]
The only solution is the constant \((q-7\delta)/5\). Subtract it and take an index
of maximum absolute difference \(M\). Then \(3M\le2M\), so \(M=0\). If there were two or more
cycles, taking the same target first from itself and then from another cycle
would require both \(q-7\) and \(q\) divisible by five.

On a single \(32\)-cycle let \(a_j\) count marks \((i,i+j)\), modulo 32.
A mark covers one cell of its own offset and two of each adjacent offset.
Offsets 3 and 4 have no marks. Counting the covered cells at offsets 4, 5 and 6 gives
\[
 2a_5=32,\qquad a_5+2a_6=32,\qquad 2a_5+a_6+2a_7=32.
\]
The first two yield \(a_5=16,\ a_6=8\), impossible in the third. Only orders
34 and 36 remain below 38.

\pdfbookmark[1]{4 Exhaustion of the two remaining orders}{section4}
\sect{4\quad Exhaustion of the two remaining orders}
\lead{Coverage}A simple 2-regular graph is a disjoint union of cycles. Its type
is a partition into parts at least seven. Recursively choose the next part
between the last part (initially seven) and the remaining sum. Output a list
only at remainder zero. Each sorted list is obtained once. In the order of
one through five parts the counts are
\[
\begin{array}{c|rrrrr|r}
 n & 1&2&3&4&5&\text{total}\\ \hline
 34&1&11&21&9&0&42\\
 36&1&12&27&15&1&56
\end{array}
\]
The totals also follow by taking the coefficient of \(z^n\) in
\(\prod_{j=7}^n(1-z^j)^{-1}\). Label each cycle consecutively from vertex zero
onward, shortest first at 34 and longest first at 36. This fixes a representative
of every light layer, including repeated lengths.

\lead{Branching}Use one Boolean choice for each unordered \(iy\) with \(i<y\)
and \(d(i,y)\ge5\). At vertex \(i\) all edges with a smaller first endpoint have
already been decided. Choose exactly \(5-\deg_H(i)\) remaining larger neighbors,
in increasing order, skipping saturated vertices. If no such subset exists the branch ends.
Zero demand gives one choice, the empty set. Two new neighbors must be at light distance at least three
by (1) with common endpoint \(i\).

\lead{Deletions and completeness}For every chosen edge delete every later edge
violating either matching in (1). For every pair of newly chosen neighbors delete
their joining edge, if eligible. This enforces each triangle at its least vertex.
Pass a copy of the remaining choices to the next level. On return restore the
demands and the bits recording earlier neighbors. These bits are distinct
within each row, so clearing the bits just inserted is exact. Every deletion
is necessary. Thus before symmetry reduction every possible completion follows
a branch. Conversely, a terminal branch meets every degree and local test.

\newpage
\lead{Symmetry}At 34 there is no symmetry cut. At 36 let \(T\) be the first
cycle length. For a vertex \(i<T\) encode its five heavy neighbors in a bit mask.
An external neighbor \(y\ge T\) uses bit \(y-T\), numbered from zero. An internal
neighbor at forward offset \(d'\in[5,T-5]\) uses position \(n-T+d'-5\).
There are no internal positions for \(T<10\). The reversed signature substitutes
\(T-d'\) for \(d'\). Include neighbors already received from earlier vertices.

Choose a labeling maximizing the forward signature of vertex zero over independent
rotations and reflections of the cycles. At zero reject a larger reversed signature
or an improvement by a rotation or reflection of one external cycle. At every other vertex
of the first cycle reject if either signature exceeds the chosen root value. Indeed,
such a vertex could be moved to zero in the indicated direction with external
labels fixed. A maximizing labeling passes all tests. Ties are retained and equal
cycles need not be exchanged. No automorphism of the heavy graph is assumed.

\lead{Results}A start is an accepted choice at zero. A call enters a vertex level,
including the initial call and any dead end, excluding partial subset choices.
Both searches ran to exhaustion. The appendix lists every case.
\begin{center}\small
\begin{tabular}{@{}crrrr@{}}
\toprule
Order & Partitions & Starts & Calls & Completions\\
\midrule
34 & 42 & 317,717 & 17,232,024 & 0\\
36 & 56 & 16,627 & 53,114,103 & 0\\
\bottomrule
\end{tabular}
\end{center}
No smaller order is possible. Together with Section~1 this proves the theorem. \(\square\)

\pdfbookmark[1]{5 Independent checks and reproduction}{section5}
\sect{5\quad Independent checks and reproduction}
\lead{Implementation}Both JavaScript programs use cyclic distances, with 99 for infinity.
At least seven labels are within four light steps, so 29 bits suffice per mask for \(n\le36\).

\lead{A second search}The C++ check uses no symmetry cuts. At vertex \(i\) forbid
later endpoints reachable from \(i\) at cost at most four before adding new edges.
This catches every short cycle using one new edge. Such a path uses only light
edges, one heavy edge with at most two light steps in any positions, or two heavy
edges. For two new edges, the later endpoints cannot yet be joined by a heavy
edge, so forbid light distance at most two between them. No completion survived
18,327,519,770 calls over all 98 cases, including 283,181,503 on \(C_{36}\).

\lead{Boolean check}Use one variable per eligible edge, negative binary clauses for (1)
and a negative ternary clause per possible heavy triangle. Direct enumeration of short
cycles in the graph of all eligible and light edges confirmed these clauses. At each vertex let \(T_{i,j}\)
mean at least \(j\) of the first \(i\) incident variables are true. Set \(T_{i,0}=1\)
and \(T_{0,j}=0\) for \(j>0\). For \(1\le j\le6\) impose
\(T_{i,j}\leftrightarrow T_{i-1,j}\lor(x_i\land T_{i-1,j-1})\), where \(x_i\) is the next variable.
Finally require threshold five and forbid six. With no symmetry cuts, CaDiCaL
proved all 98 formulas unsatisfiable. DRAT-trim verified each proof. A second checker verified all 98 by unit propagation.
The package includes the proof for \(8+8+9+11\) and its verifier, \ms{certificate/check.py}.

\small
\lead{Contributions}Joshua Wicoff directed the research and set the checks. OpenAI GPT models developed the constructions and proofs, wrote the code and paper, ran the computations and checked the results. No human mathematical verification or priority is claimed. Original code is MIT-licensed.

\pdfbookmark[1]{References}{sectionR}
\sect{References}
\begingroup\small\setlength{\parskip}{3pt}
\hangindent=1.6em [1] G. Araujo-Pardo, C. De la Cruz, M. Matamala and M. A. Piza\~na.
\href{https://xamanek.izt.uam.mx/map/papers/wcages14.pdf}{Weighted cages}.
\emph{Discrete Applied Mathematics} \textbf{384} (2026), 293--308.
DOI 10.1016/j.dam.2025.12.047. Numbering follows the author version, pp.~2--4, 8--13, 19, 21.

\hangindent=1.6em [2] C. M. De la Cruz Torres, with G. Araujo-Pardo, M. Matamala and M. Piza\~na.
\href{https://xamanek.izt.uam.mx/coloquio/2025/ResumenesColoquioVNL2025.pdf\#page=13}{Jaulas pesadas}.
\emph{XL Coloquio V\'ictor Neumann-Lara}, Xalapa, 2025,
\emph{Participaciones}, p.~8 (PDF p.~13). Thesis report abstract.
\endgroup
\normalsize

\newpage
\pdfbookmark[1]{Appendix Search ledger by light layer}{sectionA}
\sect{Appendix\quad Search ledger by light layer}
{\small Parts are in processing order. Depth is the largest number of
vertices already completed at entry to a call. All rows finished with zero completions.
The first column of each table is the key for a single-case replay.\par}
\vspace{6pt}
\begin{minipage}[t]{.477\linewidth}
{\sffamily\bfseries\color{ink}Order 34}\par\vspace{3pt}
{\fontsize{9}{10.1}\selectfont\setlength{\tabcolsep}{2.5pt}
\renewcommand{\arraystretch}{.94}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrr@{}}
\toprule
Parts & Starts & Calls & Depth \\
\midrule
7+7+7+13 & 10,010 & 438,075 & 5 \\
7+7+8+12 & 9,933 & 528,286 & 5 \\
7+7+9+11 & 9,910 & 536,129 & 4 \\
7+7+10+10 & 9,915 & 998,316 & 5 \\
7+7+20 & 9,919 & 578,324 & 5 \\
\addlinespace[1.6pt]
7+8+8+11 & 9,856 & 970,817 & 5 \\
7+8+9+10 & 9,831 & 1,367,272 & 5 \\
7+8+19 & 9,842 & 941,299 & 5 \\
7+9+9+9 & 9,801 & 903,070 & 5 \\
7+9+18 & 9,819 & 879,328 & 5 \\
\addlinespace[1.6pt]
7+10+17 & 9,826 & 1,338,207 & 5 \\
7+11+16 & 9,828 & 1,029,749 & 5 \\
7+12+15 & 9,828 & 829,669 & 5 \\
7+13+14 & 9,828 & 924,925 & 5 \\
7+27 & 9,828 & 935,875 & 5 \\
\addlinespace[1.6pt]
8+8+8+10 & 7,120 & 179,121 & 6 \\
8+8+9+9 & 7,092 & 154,909 & 3 \\
8+8+18 & 7,110 & 150,751 & 6 \\
8+9+17 & 7,089 & 138,262 & 4 \\
8+10+16 & 7,096 & 172,337 & 7 \\
\addlinespace[1.6pt]
8+11+15 & 7,098 & 150,539 & 7 \\
8+12+14 & 7,098 & 134,303 & 4 \\
8+13+13 & 7,098 & 141,285 & 6 \\
8+26 & 7,098 & 142,169 & 7 \\
9+9+16 & 4,996 & 41,789 & 2 \\
\addlinespace[1.6pt]
9+10+15 & 5,003 & 39,604 & 8 \\
9+11+14 & 5,005 & 38,578 & 2 \\
9+12+13 & 5,005 & 41,042 & 2 \\
9+25 & 5,005 & 40,226 & 8 \\
10+10+14 & 6,160 & 242,061 & 7 \\
\addlinespace[1.6pt]
10+11+13 & 6,162 & 189,775 & 5 \\
10+12+12 & 6,162 & 162,595 & 4 \\
10+24 & 6,162 & 194,371 & 7 \\
11+11+12 & 6,463 & 206,620 & 4 \\
11+23 & 6,463 & 234,854 & 10 \\
\addlinespace[1.6pt]
12+22 & 6,171 & 188,970 & 5 \\
13+21 & 6,139 & 158,348 & 6 \\
14+20 & 6,189 & 169,964 & 10 \\
15+19 & 6,194 & 186,429 & 7 \\
16+18 & 6,189 & 186,244 & 7 \\
\addlinespace[1.6pt]
17+17 & 6,188 & 169,015 & 5 \\
34 & 6,188 & 178,522 & 7 \\
\bottomrule
\end{tabular*}}
\par\vspace{9pt}
{\small\raggedright
\textbf{Check on \(C_{36}\).} Five offsets in \(5,\ldots,31\) must have gaps at least three.
Subtract \(0,2,4,6,8\) in order to get a 5-subset of 19 sites. Reflection fixes the middle and exchanges nine pairs. A fixed subset uses the middle and two pairs. This gives
\((\binom{19}5+\binom92)/2=5{,}832\) starts.\par
\vspace{2pt}
\textbf{Replay.} Use \ms{node search.js 28+8} for one case. Omit the argument for all 98 rows and 70,346,127 calls.\par}

\end{minipage}\hfill%
\begin{minipage}[t]{.477\linewidth}
{\sffamily\bfseries\color{ink}Order 36}\par\vspace{3pt}
{\fontsize{9}{10.1}\selectfont\setlength{\tabcolsep}{2.5pt}
\renewcommand{\arraystretch}{.94}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrr@{}}
\toprule
Parts & Starts & Calls & Depth \\
\midrule
8+7+7+7+7 & 16 & 2,318 & 4 \\
15+7+7+7 & 49 & 5,414 & 5 \\
14+8+7+7 & 50 & 215,436 & 11 \\
13+9+7+7 & 40 & 46,532 & 7 \\
12+10+7+7 & 38 & 18,857 & 10 \\
\addlinespace[1.6pt]
11+11+7+7 & 29 & 32,906 & 5 \\
22+7+7 & 238 & 172,899 & 8 \\
13+8+8+7 & 45 & 74,774 & 8 \\
12+9+8+7 & 42 & 1,119 & 7 \\
11+10+8+7 & 34 & 1,491,169 & 10 \\
\addlinespace[1.6pt]
21+8+7 & 217 & 386,173 & 13 \\
11+9+9+7 & 33 & 55,792 & 10 \\
10+10+9+7 & 41 & 64,210 & 8 \\
20+9+7 & 181 & 640,385 & 13 \\
19+10+7 & 153 & 423,053 & 11 \\
\addlinespace[1.6pt]
18+11+7 & 129 & 206,613 & 13 \\
17+12+7 & 120 & 340,119 & 12 \\
16+13+7 & 101 & 85,314 & 9 \\
15+14+7 & 91 & 44,566 & 14 \\
29+7 & 1,187 & 1,878,578 & 13 \\
\addlinespace[1.6pt]
12+8+8+8 & 48 & 7,478 & 11 \\
11+9+8+8 & 37 & 350,537 & 15 \\
10+10+8+8 & 46 & 116,530 & 9 \\
20+8+8 & 205 & 997,895 & 16 \\
10+9+9+8 & 44 & 82,903 & 9 \\
\addlinespace[1.6pt]
19+9+8 & 159 & 247,251 & 18 \\
18+10+8 & 145 & 1,109,286 & 16 \\
17+11+8 & 111 & 681,871 & 16 \\
16+12+8 & 116 & 163,859 & 15 \\
15+13+8 & 88 & 149,568 & 14 \\
\addlinespace[1.6pt]
14+14+8 & 91 & 1,923,624 & 13 \\
28+8 & 1,063 & 2,290,046 & 17 \\
9+9+9+9 & 27 & 1,484 & 7 \\
18+9+9 & 136 & 367,802 & 13 \\
17+10+9 & 112 & 1,526,636 & 15 \\
\addlinespace[1.6pt]
16+11+9 & 97 & 174,262 & 15 \\
15+12+9 & 90 & 185,713 & 14 \\
14+13+9 & 77 & 1,223,783 & 13 \\
27+9 & 809 & 2,019,574 & 19 \\
16+10+10 & 105 & 503,690 & 15 \\
\addlinespace[1.6pt]
15+11+10 & 81 & 585,070 & 14 \\
14+12+10 & 87 & 2,314,367 & 13 \\
13+13+10 & 65 & 610,137 & 12 \\
26+10 & 730 & 4,705,977 & 15 \\
14+11+11 & 71 & 1,974,258 & 13 \\
\addlinespace[1.6pt]
13+12+11 & 66 & 468,753 & 11 \\
25+11 & 566 & 1,735,109 & 17 \\
12+12+12 & 74 & 2,625 & 10 \\
24+12 & 552 & 1,183,186 & 18 \\
23+13 & 432 & 946,667 & 14 \\
\addlinespace[1.6pt]
22+14 & 411 & 895,659 & 16 \\
21+15 & 349 & 1,828,221 & 19 \\
20+16 & 326 & 1,482,257 & 17 \\
19+17 & 274 & 649,914 & 18 \\
18+18 & 271 & 725,834 & 16 \\
\addlinespace[1.6pt]
36 & 5,832 & 12,696,050 & 19 \\
\bottomrule
\end{tabular*}}
\end{minipage}
\end{document}